\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Undecidability of Rationality over the Complex Numbers},
 pdfauthor={Sayed Barez},pdfsubject={Rationality and stable rationality of smooth projective varieties}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}[section]
\newtheorem{prop}[lem]{Proposition}
\newtheorem{cor}[lem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\Aff}{\mathbb A}
\newcommand{\QQ}{\overline{\Q}}
\newcommand{\OOg}{\Z[i]}
\newcommand{\Pset}{\mathcal P}
\newcommand{\XX}{\mathcal X}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}

\allowdisplaybreaks[2]
\title{Undecidability of Rationality\\over the Complex Numbers}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We construct a smooth projective family over an open subset of the affine line over $\mathbb Q$ in which rationality, stable rationality and retract rationality over $\mathbb C$ are each complete for the computably enumerable sets. The sole input is an algebraic parameter. A single reduction sends halting programs to rational fibers and nonhalting programs to fibers that are not retract rational. All complex fibers are diffeomorphic, and each admits a dominant rational map of degree two from projective space of the same dimension. The construction encodes a prime by an elliptic isogeny and recovers it after reduction at a fixed ordinary prime. Specializing a rational curve through two prescribed residue points forces an arithmetic witness over the function field of a canonical hypersurface.
\end{abstract}

\section{Introduction}\label{sec:intro}

Given equations for a smooth projective variety $X$ of dimension $N$,
can one decide whether $X$ is birational over $\C$ to $\PP^N$?
We consider equations with algebraic coefficients, so the input has
a finite description. We show that the problem already encodes
halting in a single family in which every fiber has a parametrization
of degree two.

Recall that $X$ is \emph{stably rational} if $X\times\PP^r$ is rational
for some $r\ge0$. It is \emph{retract rational} if nonempty open sets
$X^\circ\subset X$ and $V\subset\Aff^m$ admit morphisms
$X^\circ\xrightarrow{i} V\xrightarrow{r} X^\circ$ with $r i=1_{X^\circ}$.
Rationality implies stable rationality, which in turn implies retract
rationality. For the second implication, restrict a birational chart
on the product to a general constant section of its projective factor
and use projection for the retraction.

\begin{thm}\label{main}
There exist a nonempty open $U\subset\Aff^1_{\Q}$ and a smooth
projective morphism $\XX\to U$ with geometrically integral fibers
$X_s$ of fixed dimension $N$ for which the following three predicates
on $s\in U(\QQ)$ are computably enumerable complete under many-one
reductions over $\C$.
\begin{enumerate}
\item $X_s$ is rational.
\item $X_s$ is stably rational.
\item $X_s$ is retract rational.
\end{enumerate}
There is one computable map $e\mapsto s_e$ for which
\begin{equation}\label{eq:halt}
 \begin{aligned}
 \text{program }e\text{ halts}
   &\ \Longleftrightarrow\ X_{s_e}\text{ is rational}\\
   &\ \Longleftrightarrow\ X_{s_e}\text{ is stably rational}\\
   &\ \Longleftrightarrow\ X_{s_e}\text{ is retract rational}.
 \end{aligned}
\end{equation}
The answers are unchanged over $\QQ$. The complex fibers are
diffeomorphic, and for every $s\in U(\C)$ there is a dominant
rational map $\PP^N_{\C}\dashrightarrow X_s$ of degree two.
\end{thm}

An algebraic parameter is given, for example, by its minimal polynomial
and an isolating region for the chosen root. The equivalences
\eqref{eq:halt} concern the parameters produced by the reduction.
The construction permits algebraic numbers of unbounded degree.
It gives no fixed small value of $N$.

\subsection{Background}

Poonen \cite[\S12.4]{poonen} records the decision problem for birational
equivalence of two varieties. Rationality fixes the second variety to
be projective space. Truong \cite{truong} gives a decision procedure
for bounded birationality. Theorem~\ref{main} implies that in our
family there is no computable bound on the degrees of parametrizations
and their inverses on all rational fibers.

Variation of rationality in smooth families is known. Hassett, Pirutka
and Tschinkel \cite{hpt} constructed smooth families of fourfolds
containing both rational and irrational fibers. Hassett, Kresch and
Tschinkel \cite{hkt} established variation of stable rationality for
threefolds. Our problem concerns the computational complexity of
recognizing the fibers from their parameters.

\subsection{The reduction}

The arithmetic construction uses two primes with different roles.
The input prime $p$ is the order of a cyclic isogeny kernel. The
reduction prime $q$ is fixed before any input is selected. In
Sections~\ref{sec:pell}--\ref{sec:prime} we encode the computation by
a projective system over a rational function field in three variables.
The system reads $p$ in the endomorphism ring $\Z[i]$ in both
characteristics. In particular the input keeps its full integer value
after reduction modulo $q$.

In Sections~\ref{sec:quad}--\ref{sec:spread} we construct a pencil of
divisors over a rational base. A solution of the arithmetic system
gives a linear space on an intersection of quadrics and hence a
birational parametrization. For the converse we specialize a curve
supplied by a retraction. The special fiber has two components, and
the curve must cross their intersection over the generic point of a
hypersurface $D$ with very ample canonical bundle. The field of that
crossing is essential. Sections~\ref{sec:chain} and~\ref{sec:valuation}
recover the arithmetic witness there. Section~\ref{sec:decision}
proves the decision statements, and Section~\ref{sec:cover} constructs
the degree-two maps and applies them to conjugacy of Cremona involutions.

\section{Defining the integers in the Gaussian integers}\label{sec:pell}

Fix a computable bijection $(e,j)\mapsto p(e,j)$ from $\N^2$, with
$0\in\N$, to the rational primes greater than five. Define
\[
 \Pset=\{p(e,j):\text{program }e\text{ halts on empty input}\}.
\]
There are infinitely many candidate primes for each $e$. By the
Davis--Putnam--Robinson--Matiyasevich theorem
\cite[Theorem~8.1]{poonen}, a fixed system of additions, multiplications
and integer constants over $\Z$ has solution set projecting onto
$\Pset$ in one distinguished coordinate $m$. Nonnegative unknowns
can be expressed by sums of four squares. To use this system for
elliptic endomorphisms we give an explicit existential definition of
$\Z$ in $\OOg$.

Call $(X,Y)$ admissible if there exist $A,B\in\OOg$ such that
\[
          X+Y\sqrt2=(A+B\sqrt2)^8,\qquad A^2-2B^2=1 .
\]
These are polynomial conditions on Gaussian integers by comparing
coefficients. In fact $X,Y$ are ordinary integers. The quotient of
the unit $A+B\sqrt2$ by its complex conjugate is an algebraic integer
all of whose conjugates have modulus one. By Kronecker's theorem it
is a root of unity. The roots of unity in
$\Q(i,\sqrt2)=\Q(\zeta_8)$ are the eighth roots, so the eighth power
of the unit is real. Comparing coefficients gives the assertion and
$X^2-2Y^2=1$.

\begin{lem}\label{pell}
For $z\in\OOg$ one has $z\in\Z$ if and only if there are admissible
pairs $(X,Y),(X',Y')$ and $a,b,c\in\OOg$ satisfying
\begin{equation}\label{eq:pell}
 3(2z^2+1)\mid Y,\qquad Ya=(2b+1)(3c+1),\qquad
 Y^3\mid Y'-2zXY .
\end{equation}
\end{lem}
\begin{proof}
The middle equality forces $Y\ne0$. The first condition gives
$|Y|>2|z|$, since $2z^2+1\ne0$ and
$3(2|z|^2-1)>2|z|$ for $|z|\ge1$. Taking imaginary parts in the
last condition yields $Y^2\mid 2X\operatorname{Im}z$ in $\Z$.
Since $\gcd(X,Y)=1$, we get $Y^2\mid 2\operatorname{Im}z$, and
the size bound forces $\operatorname{Im}z=0$.

Conversely let $z\in\Z$. The unit $3+2\sqrt2$ has finite order
modulo $3(2z^2+1)$ in the unit group of the finite quotient of
$\Z[\sqrt2]$. Take a positive power congruent to one, then take its
eighth power as $X+Y\sqrt2$. For the middle equation choose $2b+1$
equal to the odd part of $|Y|$ and $3c+1=2^{2l}$ with $2l$ at least
the exponent of two in $Y$. Their product is divisible by $Y$.
Take $(X+Y\sqrt2)^{2z}$ for the second admissible pair. For $z>0$
the coefficient of $\sqrt2$ is congruent modulo $Y^3$ to
$2zX^{2z-1}Y\equiv2zXY$, since $X^2\equiv1\bmod Y^2$.
For $z<0$ use the inverse $X-Y\sqrt2$, and for $z=0$ take $(1,0)$.
\end{proof}

Each divisibility condition introduces only a quotient variable.
Impose Lemma~\ref{pell} on the original integer variables. The resulting
fixed system over $\OOg$ has distinguished solution set exactly
$\Pset\subset\Z\subset\OOg$.

\section{Projective arithmetic in two characteristics}\label{sec:twist}

Let $k$ be an algebraically closed field of characteristic zero, or of prime
characteristic $q\equiv1\bmod4$, $q>5$. Write
\[
 E:y^2=g(x)=x^3-x,\qquad B_s:y^2=g_s(x)=x(x-1)(x-s)
\]
with $s\ne0,1,-2$. Choose $i\in k$ with $i^2=-1$. The automorphism
$(x,y)\mapsto(-x,iy)$ gives an action of $\OOg$ on $E$. In positive
characteristic the coefficient of $x^{q-1}$ in $(x^3-x)^{(q-1)/2}$
is, up to sign, $\binom{(q-1)/2}{(q-1)/4}$, nonzero modulo $q$.
By the Hasse invariant criterion, $E$ is ordinary. In either
characteristic the classification of elliptic endomorphism rings and
maximality of $\OOg$ in $\Q(i)$ now give
\begin{equation}\label{eq:ring}
                         \End_k(E)=\OOg .
\end{equation}
See \cite[Chaps.~III and V]{silver}. This endomorphism ring has
characteristic zero even when $k$ has characteristic $q$.

\subsection{Homomorphisms as points on twists}

Put $F=k(t_1,t_2,t_3)$. Write $P,Q,R$ for the three generic projections
of $E\times E\times B_s$. Its function field is
\[
      L=F\big(\sqrt{g(t_1)},\sqrt{g(t_2)},\sqrt{g_s(t_3)}\big).
\]
The radicands have independent square classes by their simple zeros
in separate variables, so $[L:F]=8$. Write $I_1=I_2=E$, $I_3=B_s$,
$(P_1,P_2,P_3)=(P,Q,R)$ and $g_E=g$, $g_{B_s}=g_s$. For a source
$I_j$ and a target $J\in\{E,B_s\}$ take the smooth projective twist
$g_{I_j}(t_j)y^2=g_J(x)$ over $F$. Multiplying $y$ by the corresponding
radical identifies it with $J$ over $L$. Its $F$-points then become
exactly the points
\[
              f(P_j)+T_0,\qquad f\in\Hom_k(I,J),\quad T_0\in J[2].
\]
Indeed, invariance under the two other changes of sign gives a point
over a purely transcendental extension of $k(I_j)$ in two variables.
A rational map from a projective line to an elliptic curve is constant,
also in positive characteristic, by L\"uroth's theorem after extending
constants. Applying this twice gives a point over $k(I_j)$. The resulting
map from $I_j$ extends by properness and is a homomorphism followed by
a translation. Oddness under inversion restricts the translation to
two-torsion. Conversely each such expression descends. Doubling now
represents exactly the values $2f(P_j)$, including the zero map.

\subsection{A conic for dependence}
The following test adapts an idea of Eisentr\"ager
\cite[\S\S2--4]{eis}. For $J=E,B_s$ put
\[
                H_J(V)=x_J(V+(0,0))+2 .
\]
This morphism to $\PP^1$ has value $2$ at the identity and has
simple zeros because $-2$ is not a branch value of the $x$-map.
For a homomorphism from the threefold to $J$, the function $H_J$
at its generic value is therefore finite and nonzero. This uses
surjectivity for a nonzero homomorphism and the value at the identity
for the zero homomorphism. For two such maps $M,N$ consider the conic
\begin{equation}\label{conic}
           H_{J_1}(M)u^2+H_{J_2}(N)v^2=w^2,\qquad [u:v:w]\in\PP^2(L).
\end{equation}
We use pairs for which $M$ is twice the sum of one projection onto
$J_1$ and a homomorphism from a second factor. The map $N$ uses the
same two factors. The third factor is unused in each test.

\begin{lem}\label{dep}
For these pairs the conic has an $L$-point exactly when the image of the pair has dimension at most one.
\end{lem}
\begin{proof}
For an image curve, the conic is defined over its function field and
has a point there by Tsen's theorem. For a point image use algebraic
closedness of $k$.

Suppose the joint image has dimension two. The inverse image under $M$
of a simple zero of $H_{J_1}$ is a disjoint union of translates of
graphs times the unused factor. It is reduced because doubling is
\'etale. Take the valuation along one component. The first coefficient
has valuation one. The restriction of $N$ to this component is a
translate of a nonzero elliptic isogeny on the free factor. Otherwise
$N$ would kill the identity component of the kernel of $M$, and the
joint image would have dimension at most one.

The second coefficient is thus a unit with nonsquare residue. Its
zeros on the translated graph have odd multiplicity, since a separable
isogeny is \'etale and the inseparable degree is a power of the odd
characteristic. Pulling back to the product with the unused curve
preserves these multiplicities. Scale a purported solution to have
minimum valuation zero. Reduction forces $v,w$ both to vanish in the
residue field. The term in $u$ then has valuation one while the other
two have valuation at least two. This is impossible.
\end{proof}

\subsection{Arithmetic operations and projectivity}

For each Gaussian unknown take two twist points representing $2aP$
and $2bQ$. Equality of the two coefficients is tested by the pair
$2(P+Q),2(aP+bQ)$. Indeed restriction of the second row to the
graph $Q=-P$ gives $2(a-b)P$. Addition and constants use the group
law on the first coordinate. For multiplication use
\[
                       2(aP+Q),\qquad 2(cP+bQ).
\]
On $Q=-aP$ the second row restricts to $2(c-ba)P$. If $c=ba$
the second row factors through the first. Otherwise its restriction
is surjective, and the joint image has dimension two. By
\eqref{eq:ring} the endomorphisms commute. All variable multiples
in these expressions are values supplied by the twists. The
morphisms defining the tests are fixed.

Finally supply $2f(R)$, $2g'(P)$ by two more twists, with $f:B_s\to E$ and $g':E\to B_s$.
Apply \eqref{conic} to
\begin{equation}\label{degree}
                 2(g'(P)+R),\qquad 2(mP+f(R)).
\end{equation}
On the graph $R=-g'(P)$ the second row restricts to $2([m]-fg')(P)$. Hence the test holds
exactly when $fg'=[m]$, since in that case the second row factors through the first.

To impose \eqref{conic} with coefficient values $[a:b]$ and $[c:d]$
use the homogeneous equation
\[
                       ad\,u^2+bc\,v^2=bd\,w^2 .
\]
At any $F$-point of the twist variables the two values have nonzero
numerators and denominators in $L$, by the choice of $H_J$.
Thus the homogeneous condition introduces no spurious solutions.
To quantify the $L$-point, take the Weil restriction of $\PP^2_L$
to $F$. Over $L$ it is a product of eight conjugate planes with the
semilinear permutation action. Impose all conjugate equations. The
Segre line bundle and its coordinate space descend by finite Galois
descent. Apply the same procedure to equalities of morphisms between
elliptic varieties, which are closed conditions by separatedness.

This gives a fixed projective system $Z_s$ over $F$. We can write it as
\begin{equation}\label{eq:inputquad}
                q_{i,s}(z_1,\ldots,z_n)=0,\qquad 1\le i\le h ,
\end{equation}
with homogeneous quadrics. Indeed choose a projective embedding followed
by a Veronese embedding of sufficiently high degree $d$. Multiply each
old equation by every monomial raising its degree to $2d$, and add the
quadratic binomials of the Veronese image. At a projective point at
least one of the multiplying monomials is nonzero. Repeat equations
so that $h\ge2$ is even and take $n\ge2$.

All defining data are over $\Q(s,t_1,t_2,t_3)$. The ring operations
use integer constants, so no choice of $i$ in the coefficient field
is required. Spread out the finitely many maps, equations and inverse
identifications. Clearing denominators excludes only finitely many
characteristics and, in each remaining characteristic, a proper
closed subset of the $s$-line at the generic $(t_1,t_2,t_3)$.
The description of the points is then proved afresh in that
characteristic by the preceding argument.

\section{An input prime that survives reduction}\label{sec:prime}

\begin{prop}\label{prop:ideal}
Let $p>5$ be prime and different from the characteristic of $k$.
Suppose $B_s$ is isomorphic to $E/C$ for a subgroup $C\subset E[p]$
of order $p$ with $iC\ne C$. Whenever the projective system above
is defined, we have
\begin{equation}\label{input}
            Z_s(F)\ne\varnothing\quad\Longleftrightarrow\quad p\in\Pset
\end{equation}
in both characteristics.
\end{prop}
\begin{proof}
Let $\alpha:E\to B_s$ be the isogeny. For $f:B_s\to E$ the
endomorphism $f\alpha$ kills $C$. Since it commutes with $i$, it
also kills $iC$. These two distinct lines span $E[p]$, so $f\alpha$
factors through $[p]$. Thus $f\alpha=[p]a$ for some $a\in\OOg$
and $f=a\widehat\alpha$ by surjectivity of $\alpha$. Taking duals
shows that every $g':E\to B_s$ has the form $\alpha b$ for some
$b\in\OOg$. In particular
\begin{equation}\label{eq:ideal}
       \{fg': f\in\Hom(B_s,E),\ g'\in\Hom(E,B_s)\}=p\OOg .
\end{equation}
The circuit forces $m$ to be a positive rational prime. The test
\eqref{degree} now forces $m=p$ because $p\OOg\cap\Z=p\Z$.
Conversely $m=p$ is realized by the isogeny and its dual.
The definition of $\Pset$ and the arithmetic tests give \eqref{input}.
\end{proof}

For every such $p$ there is a line $C$ as required. Otherwise $i$
would act as a scalar $c$ on $E[p]$. Choose an integer representative
with $|c|\le p/2$. Then $i-[c]$ would factor through $[p]$, forcing
its degree $c^2+1$ to be divisible by $p^2$, a contradiction.
In characteristic zero one can compute the quotient and order its
two-torsion to obtain a Legendre parameter $\lambda_p\in\QQ$. This is
effective by division polynomials and the finite subgroup quotient,
or by enumerating isogeny formulas of the prescribed degree and
checking the kernel on $E[p]$.

At any place over a fixed ordinary $q$ different from $p$, good reduction of $E$
identifies its prime-to-$q$ torsion after finite extension with the special torsion and
respects $i$. The quotient by the finite \'etale subgroup has good reduction and
specializes to the same subgroup quotient \cite[Chapters III and VII]{silver}. The
Legendre parameter is a cross-ratio of four distinct branch sections on the quotient
line. The branch sections remain distinct modulo $q$ since 2 is invertible, so this
parameter has reduction away from $0,1,\infty$. These assertions can equally be checked
in a smooth Weierstrass model by the differences of the three distinct roots of its
cubic.

Different primes $p$ give different isomorphism classes of the quotient
curve, even after reduction at the same ordinary prime $q$. In fact
its isomorphism class determines the composition ideal
\eqref{eq:ideal} inside $\End(E)$, which recovers $p$. For any
fixed finite excluded sets of parameters in the two characteristics,
only finitely many input primes can meet either set, even when all
places above $q$ are allowed.

\section{Two nested intersections of quadrics}\label{sec:quad}

Work first over the generic parameter $s$ in characteristic zero.
Suppress $s$ in the quadrics $q_i$ of \eqref{eq:inputquad}. Set
$a=hn$ and $j=h-1$. Choose integers satisfying
\begin{equation}\label{eq:size}
        R_0\ge a+3h+4,\qquad 2^l\ge h+R_0,\qquad b=l+4.
\end{equation}
Let $B=\PP^b$ be the base of the construction, distinct from the
elliptic curve $B_s$. Use affine coordinates $x_0,\ldots,x_{l+2},v$
on $B$ and put
\begin{equation}\label{eq:flag}
 t_i=x_{l-1+i}/x_0\quad(1\le i\le3),\qquad
 u_1=x_0,\quad u_i=x_{i-1}/x_0\quad(2\le i\le l).
\end{equation}
The $t_i$ and $u_i$ form a rational coordinate system on the
$x$-space. Choose $h+R_0$ distinct squarefree monomials
$b_1,\ldots,b_h,d_1,\ldots,d_{R_0}$ in the $u_i$, allowing $1$.
For $1\le r\le h/2$ choose the first $h$ in pairs
\[
        b_{2r-1}=a_r,\qquad b_{2r}=u_1a_r,
\]
where the $a_r$ are distinct squarefree monomials in $u_2,\ldots,u_l$.
This is possible by \eqref{eq:size}. Choose the $d_\nu$ among the
unused monomials. The exponent vectors of all $h+R_0$ monomials are
distinct modulo two.

Over the function field of the $x$-space take projective coordinates
$Z_1,\ldots,Z_h,W$, where each $Z_m$ is a block of $n$ entries and
$W=(W_1,\ldots,W_{R_0})$. Denote the tail $(W_{j+1},\ldots,W_{R_0})$
by $W'$. Put
\begin{equation}\label{eq:firstq}
 \begin{aligned}
        A_i&=\sum_{m=1}^h b_m q_i(Z_m) &&(1\le i\le h),\\
        Q_i&=A_i+\sum_{\nu>j}d_\nu W_\nu^2+u_1^3 M_i
                       &&(1\le i<h),
 \end{aligned}
\end{equation}
where $M_i$ are general quadrics with rational coefficients in which
each monomial contains an entry of $W'$. Write $P$ for the intersection
$Q_1=\cdots=Q_j=0$. Over $B$ take the last linear system to be spanned by
\[
       Q_h^0=A_h+\sum_{\nu=1}^{R_0}d_\nu W_\nu^2,\qquad
       u_1^3W_\nu C,\quad u_1^3vW_\nu C
\]
for every projective coordinate $C$ and $1\le\nu\le R_0$. After
scaling, a general member has the form
\begin{equation}\label{last}
                      Q_h=Q_h^0+u_1^3(M+vM')
\end{equation}
with $M,M'$ general quadrics whose monomials contain an entry of $W$.
Let $V$ be the intersection of all $h$ quadrics over the function
field of $B$. The first $j$ equations vanish on a fixed plane. The
last equation contains a square for every coordinate of $W$, including
the $j$ coordinates on that plane.

\begin{lem}\label{smooth}
The forms can be chosen so that $P$ and $V$ are smooth geometrically
integral complete intersections of the expected dimensions. Moreover
$P$ is rational over the function field of the $x$-space. A solution
of \eqref{eq:inputquad} over $F$ gives a linear $(h-1)$-plane on
every intersection obtained by varying the last member, and makes
each smooth such complete intersection rational over its ground field
containing $F$.
\end{lem}
\begin{proof}
Work over an algebraic closure of the relevant function field and
write $D_0=a+R_0-1$ for the projective ambient dimension. In a chart
where a coordinate of $W'$ is one, the variable coefficients in each
equation independently give arbitrary affine first jets. Indeed the
products of that coordinate with all coordinates include a constant
and all linear functions on the chart. For $m=j$ or $h$, a singular
point imposes $m$ value conditions and differential rank loss of
codimension $D_0-m+1$. The sum exceeds $D_0$.

On $W'=0$ impose full row rank of the matrix of partial derivatives
in the $W'$ variables at every point of the remaining projective
space. At a fixed such point the matrix is arbitrary by the mixed
monomials. Rank drop has codimension
\[
                  R_0-j-m+1>a+j-1 ,
\]
which exceeds the dimension of that space. The projections of both
bad incidences have proper closures. One can thus choose the first
$j$ equations so that both conditions hold for a general last
equation. Rational tuples are Zariski dense over any extension of
$\Q$. The expected intersections are nonempty by dimension, and
any two components would meet since $D_0\ge2h$, contradicting
smoothness.

For a smooth intersection of $m$ quadrics containing a linear
$\PP^{m-1}$ over the ground field, write the coordinates as
$(\lambda,y)$ along the plane and a complement. The equations have
the form
\[
                         L(y)\lambda+c(y)=0
\]
with $L(y)$ an $m\times m$ matrix of linear forms. For each nonzero
$\lambda$, smoothness along the plane gives surjectivity of
$y\mapsto L(y)\lambda$. If the affine $y$-space has dimension $d$,
the incidence of pairs $([\lambda],y)$ with $L(y)\lambda=0$ has
dimension $(m-1)+d-m=d-1$. Thus $L(y)$ is generically invertible
and $\lambda=-L(y)^{-1}c(y)$ inverts projection from the plane.

For $P$ the plane is $Z_1=\cdots=Z_h=W'=0$. For a nonzero solution
$z$ of \eqref{eq:inputquad} use
\begin{equation}\label{eq:plane}
             Z_m=\lambda_m z\quad(1\le m\le h),\qquad W=0.
\end{equation}
Each $A_i$ vanishes on this plane, as do all the terms involving $W$.
This applies to every linear combination in the last system, including
combinations with coefficients in the base function field.
\end{proof}

\section{A pencil with prescribed intersection}\label{sec:pencil}

On the component of the first $j$ equations dominating $B$, take
the closure of the graph of the rational map given by the last
linear system, keeping the original projective coordinates.
Resolve the graph in characteristic zero \cite{bm}. We obtain a
smooth projective model $\rho:M_0\to B$, a morphism $\phi$ to the
projective space of the system, and a dense open on which the
birational models agree. The induced system on
$\mathcal L=\phi^*\mathcal O(1)$ is base point free. Its image
has dimension at least two. Indeed, where $W_\nu\ne0$ the ratios
of $W_\nu C$ recover the projective fiber coordinates, and $P$
has dimension at least two and is not contained in $W=0$.

Choose a general member $Y$ corresponding to \eqref{last}. By
Bertini it is smooth and geometrically integral. It dominates $B$
with generic fiber birational to $V$. To see this, work first on
the common dense chart. A general hyperplane contains none of the
images of the finitely many components of its complement, and the
smooth intersection of Lemma~\ref{smooth} meets the chart densely.
The total variety $Y$ is itself rational over the coefficient field.
On the chart $M'\ne0$, solve \eqref{last} for $v$. This is a dense
chart for general $M'$ because some product $W_\nu C$ is nonzero
on $P$. The preceding equations are independent of $v$ and $P$
is rational over the function field of the $x$-space.

Take a general degree $b+2$ hypersurface $D\subset B$ and write
\[
                 H=\rho^{-1}(D),\qquad I=H\cap Y .
\]
Bertini on $M_0$ and on $Y$ gives smooth geometrically integral
$H$ and $I$, with $H$ transverse to $Y$. By adjunction
$\omega_D=\mathcal O_D(1)$, which is very ample. We also require that
the generic point of $D$ lie in the good base open of the quadratic
models, that projection to the $x$-space be dominant and generically
finite, and that the equation of $D$ on the line
$x_0=\cdots=x_{l+2}=0$ have full affine degree in $v$ with simple
roots. The last two open conditions hold for a Fermat hypersurface
in characteristic zero, so all the conditions can be imposed together.

Over the generic point of $D$ we shall use two consequences.
\begin{enumerate}
\item The generic fiber of $H\to D$ is rational by the fixed plane
in Lemma~\ref{smooth}. Its common chart with the quadratic model
meets $H\setminus I$.
\item Every point of $I$ over the generic point of $D$ maps to an
actual solution of all $h$ quadrics over the same field. To include
exceptional points, write $F_a$ for the original entries of the last
system and $y_a$ for the projective graph coordinates. The first $j$
equations and all relations $F_a y_c=F_c y_a$ hold by closure.
At a point with $\sum_a c_a y_a=0$, choose $y_c\ne0$. Then
\[
   y_c\sum_a c_a F_a=F_c\sum_a c_a y_a=0 .
\]
Thus the original last equation holds even on the exceptional locus.
\end{enumerate}

Let $y,d$ denote the defining sections of $Y,H$. Take a general
section $w$ of the system spanned by products of sections of the
last system with pullbacks of degree $b+2$ forms on $B$. This system
is base point free, and its image has dimension at least two by the
Segre description. On $M_0$ consider the pencil
\begin{equation}\label{pencil}
                             yd=T w .
\end{equation}
A general member is smooth and geometrically integral by openness,
using the general member $w=0$ at infinity. On the common chart over
the generic point of $B$, the pencil retains the first $j$ quadrics
and replaces the last by a linear combination in the system of
Section~\ref{sec:quad}. At $T=0$ the last equation there is $dQ_h=0$
with $d\ne0$. Smooth geometric integrality of the quadratic model
and dense intersection with the common chart therefore hold on a
nonempty open of the $T$-line. Intersecting the two opens gives
smooth projective members birational over $B$ to this quadratic
model. They have dimension
\begin{equation}\label{eq:dimension}
                       N=b+a+R_0-1-h .
\end{equation}
If \eqref{eq:inputquad} has an $F$-point, the plane \eqref{eq:plane}
gives rationality of the generic fiber by projection. Since $B$ is
rational, the total member is rational as well. This uses the plane on
the original intersection of quadrics, so no lifting of the plane to
the resolution is required.

\section{One reduction prime for the whole family}\label{sec:spread}

Make the preceding choices over $\Q(s)$ with rational tuples for
the general coefficients. Spread out the finite data over a nonempty
open of the affine $s$-line over $\Z[1/N_0]$ for some $N_0>0$.
Include the arithmetic system, $M_0$, its morphisms to $B$ and to
the graph, the line bundles, and the sections $y,d,w$. We require
the following properties.

\begin{itemize}
\item For the configuration at $T=0$ require $M_0,D,H,Y,I$ to be
smooth and geometrically integral of the indicated dimensions, with
$H$ and $Y$ distinct and transverse. Keep the coordinate conditions
on $D$, the rational chart on $H$ over the generic point of $D$
meeting $H\setminus I$, and the graph identities there.
\item In characteristic zero require the member of \eqref{pencil}
to be smooth and geometrically integral with the dense quadratic
chart of Section~\ref{sec:pencil}.
\end{itemize}

The first set of requirements holds after shrinking the parameter
base. Smoothness, geometric integrality and transversality spread out.
Clear denominators to spread out the specified inverse maps on dense
charts. Dominance and nonempty intersection with these charts over
the generic point of $D$ persist after shrinking by constructibility
and geometric integrality. For the exceptional points, the map to
the closed graph is a morphism and the identities of sections
spread as equalities everywhere over the good base open containing
the generic point of $D$. This uses resolution only in characteristic
zero.

The first set thus holds over a nonempty open of the residue $s$-line
for all but finitely many primes. Indeed we may take a principal
open given by a nonzero polynomial in $s$ with integral coefficients,
excluding finitely many characteristics. The second set holds on
an open of the $(s,T)$-plane in characteristic zero containing its
generic point. Only finitely many constants $T$ make a fixed nonzero
defining polynomial identically zero as a polynomial in $s$.

Choose a prime $q>5$ congruent to $1$ modulo $4$ outside these
finite exceptions and put $T=q$ once and for all. Infinitely many
such primes exist. After shrinking the characteristic-zero $s$-line
to $U$ we have our smooth projective family $\XX\to U$ over $\Q$.
The good residue open in characteristic $q$ has also been fixed.
There the equation $yd=qw$ becomes $yd=0$, so the special fiber
is the union $Y\cup H$.

By Section~\ref{sec:prime}, for all but finitely many primes $p$
the parameter $\lambda_p$ lies in $U$ and its reduction belongs to the good
residue open at every place over $q$. Indeed equal reduced parameters
would yield equal quotient elliptic curves, which determine the input
prime by \eqref{eq:ideal}. Further shrinking by a nonempty open in
characteristic zero preserves this conclusion.

\section{A rational chain across the special fiber}\label{sec:chain}

The converse to our construction requires a point over the precise
field $k(D)$. We first explain why a rational curve through the
canonical generic point cannot move that point, even in positive
characteristic.

\begin{lem}\label{lem:rigid}
Let $D$ be a smooth projective integral variety of positive dimension
over an algebraically closed field $k$ with very ample $\omega_D$.
Put $K_0=k(D)$, and let $\eta\in D(K_0)$ be the point induced by the
identity on $k(D)$. Every $K_0$-morphism
$\PP^1_{K_0}\to D_{K_0}$ sending some $K_0$-point to $\eta$ is
constant with value $\eta$.
\end{lem}
\begin{proof}
Move the marked parameter to zero. Spreading the map gives a rational
map $f:D\times\PP^1\dashrightarrow D$ whose restriction to the zero
slice is generically the identity. It is defined at every point of
codimension one by properness. For $m=\dim D$ and any
$\omega\in H^0(D,\omega_D)$, the pullback $f^*\omega$ is a regular
$m$-form in codimension one, hence everywhere since the source is
smooth. The product decomposition of differentials and
$H^0(\PP^1,\Omega^1)=0$ give
\[
 H^0(D\times\PP^1,\Omega^m_{D\times\PP^1})
              =\operatorname{pr}_1^* H^0(D,\omega_D).
\]
Restriction to the zero slice shows that
$f^*\omega=\operatorname{pr}_1^*\omega$ for every $\omega$. Choose
a nonzero form $\omega_0$. The equality for $\omega_0$ implies its
pullback is nonzero. Dividing by it gives equality of the pullbacks
of every ratio $\omega/\omega_0$. These ratios give the canonical
embedding, so $f=\operatorname{pr}_1$ as rational maps. Restricting
to the generic line proves the assertion. This use of ratios also
excludes purely inseparable variation in the line parameter.
\end{proof}

\begin{lem}[Specialization of a retraction]\label{cross}
Let $\mathfrak X$ be proper and flat over a complete discrete valuation
ring with algebraically closed residue field $k$. Suppose the generic
fiber is smooth and geometrically integral and the reduced special
fiber is $Y\cup H$, with smooth components meeting in $I$. Assume
$\mathfrak X$ is smooth over the ring off $I$ on the special fiber.
Let $H\to D$ have rational generic fiber with $D$ as in
Lemma~\ref{lem:rigid}. Suppose $H\setminus I$ meets that generic fiber
and $Y\setminus I\ne\varnothing$. If the generic fiber is geometrically
retract rational, there is a point of $I(k(D))$ mapping to $\eta$.
\end{lem}
\begin{proof}
Descend the retraction to a finite extension of the fraction field
and replace the valuation ring accordingly. The residue field remains
$k$, and smoothness off $I$ is preserved. Extend once more to a complete
discrete valuation ring $\mathcal O$ with residue field $K_0=k(D)$.
For example take a separating transcendence basis, adjoin independent
lifts of its elements, localize the polynomial extension at the
uniformizer and complete. Lift the remaining finite separable residue
extension by an unramified extension. Write $K$ for the fraction field
of $\mathcal O$.

\medskip
\noindent\emph{Two sections.}

Take a $K_0$-point of $H\setminus I$ over $\eta$ using rationality
of the generic fiber and infinitude of $K_0$. Take a constant point
of $Y\setminus I$. Both lift to sections with generic values in the
retraction open. Indeed, choose an \'etale chart to affine space over
$\mathcal O$ at either smooth point. Hensel's lemma lifts each choice
of coordinates with the prescribed residues. The product of these
residue classes is Zariski dense in the generic affine space since
each class is infinite. The complement of the retraction open in
the generic chart has smaller dimension, and so does the closure of
its image. We can therefore avoid it.

The two lifted generic points are joined by a morphism $\PP^1_K\to
\mathfrak X_K$. Map them to the affine open of the retraction, take
the line through their images and compose on the domain of definition
with the retraction. Properness extends the map across the missing
points. This gives a rational map from the regular Noetherian surface
$\PP^1_{\mathcal O}$ to $\mathfrak X_{\mathcal O}$ defined on its
entire generic fiber. Elimination of indeterminacy for surfaces
\cite[Lemma~54.4.3]{stacks} makes it a morphism after finitely many
blowups at closed points of special fibers. The marked sections lift
by properness, and separatedness preserves their prescribed images.

\medskip
\noindent\emph{The residue fields of the junctions.}

Initially the special fiber of the source is one $\PP^1_{K_0}$.
Blowing up a $K_0$-rational smooth point of the reduced fiber adds a
projective line meeting the old component at a rational point.
Blowing up a rational crossing subdivides the corresponding edge,
again with rational junctions. Strict transforms of the regular
components remain isomorphic to them. If a center has residue field
strictly larger than $K_0$, every point lying above it, even after
further blowups, has residue field containing that extension. Such a
center can neither be a rational junction nor acquire a rational
endpoint above it. Thus the two lifted sections meet a connected tree
of projective lines over $K_0$ joined at $K_0$-points. Multiplicities
of the components do not enter this argument.

\medskip
\noindent\emph{The first crossing.}
Each line has irreducible image, contained in $H$ or in $Y$.
Starting at the section in $H\setminus I$, the chain must meet $I$
at a rational junction before it reaches $Y\setminus I$. On each
successive line whose image lies in $H$, compose with $H\to D$.
The first marked point maps to $\eta$. Lemma~\ref{lem:rigid}
makes its entire line map to $\eta$, so the next junction also
maps to $\eta$. Induction along the chain proves that the first
crossing is a $K_0$-point of $I$ over $\eta$.

\end{proof}

\subsection{Application to the pencil}

Let $s$ be an algebraic parameter in the chosen open with good
reduction data at a place above $q$. Complete a number field of
definition at this place and take the completion of its maximal
unramified extension. The residue field is $k=\overline{\F}_q$.
The member $yd=qw$ is proper over this ring. Flatness follows
locally since its defining section remains a nonzerodivisor on the
smooth integral special fiber of the ambient model. The special fiber
is $Y\cup H$ with multiplicity one on each component. The relative
Jacobian criterion gives smoothness over the ring on the two open
strata off $I$. No regularity of the total space along $I$ is needed.

If the complex fiber is retract rational, the retraction data already
exist over $\QQ$. Indeed the opens, morphisms and identity of the
composite are data of finite presentation. Spread them over a finitely
generated algebra, shrink to retain nonempty domains and the identities,
and specialize to a closed point over the smaller algebraically closed
field. They descend further to a number field. Taking the completion
as above, Lemma~\ref{cross} gives the required point over $k(D)$.
The graph identities of Section~\ref{sec:pencil} take this point to
a solution of \eqref{eq:firstq} and \eqref{last} over that same field.

\section{Recovering the arithmetic witness}\label{sec:valuation}

Work at the reduced parameter $\bar s$ with $k=\overline{\F}_q$.
Choose a simple affine root of the equation of $D$ on the line
where $x_0=\cdots=x_{l+2}=0$. At this point the $x_i$ are regular
parameters on $D$, since the $v$-derivative is nonzero. Blow up the
point and take the exceptional divisor valuation in the $x_0$-chart.
Its residue field is $k(u_2,\ldots,u_l,t_1,t_2,t_3)$ by
\eqref{eq:flag}. Successively take the $u_2,\ldots,u_l$ coordinate
valuations on the residue fields. Their composite with the first
valuation gives a valuation $\nu$ of $k(D)$ with
\[
 \Gamma_\nu=\Z^l_{\rm lex},\qquad
 \nu(u_i)=e_i,\qquad \kappa(\nu)=F=k(t_1,t_2,t_3),
\]
where $e_i$ are the standard basis vectors. The $t_i$ reduce to
their namesakes. The valuation is trivial on $F$ and $\nu(v)\ge0$.

Take a nonzero tuple representing the point of the $h$ quadrics
obtained in Section~\ref{sec:chain}. Let $c$ be the smallest valuation
of its coordinates, assigning $+\infty$ to zero. Let $\mu$ be the
minimum of the finite entries in the list
\[
    \nu(b_m)+2\min_\alpha\nu(Z_{m,\alpha}),\qquad
    \nu(d_\lambda)+2\nu(W_\lambda).
\]
There is a unique minimizing block or coordinate, because the monomial
values are distinct modulo $2\Z^l$. All nonzero coefficients of the
original $q_i$ are units. Every perturbation monomial, including
those multiplied by $v$, has valuation at least
\[
                2c+(3,0,\ldots,0)>2c+(1,\ldots,1)\ge\mu .
\]

If a $W$ coordinate minimizes, its square in \eqref{last} cannot
cancel, since the last equation includes every $W$ square. If a block
$m$ minimizes, divide every equation by $b_m Z_{m,\alpha}^2$ for
an entry attaining the minimum within that block. All other blocks,
all $W$ terms and every perturbation vanish after reduction. The
remaining residue vector has a coordinate equal to one and solves
\eqref{eq:inputquad} over $F$. In particular for the retained
parameters $\lambda_p$ we have proved
\begin{equation}\label{eq:back}
 X_{\lambda_p}\text{ retract rational over }\C
 \ \Longrightarrow\ Z_{\bar\lambda_p}(F)\ne\varnothing
 \ \Longrightarrow\ p\in\Pset ,
\end{equation}
where the last implication uses Proposition~\ref{prop:ideal} in
characteristic $q$.

The role of the two components can also be seen in characteristic
zero. The variety $Y$ is rational by elimination of $v$ in
Section~\ref{sec:pencil}. Yet on a negative input its projection to
$B$ cannot have a rational section. Such a section would extend over
the local ring at the generic point of $D$ by properness, giving
a point in $I$ above that generic point. The same valuation argument
in characteristic zero would then contradict \eqref{input}.
The use of the two sections of the degenerating family in
Lemma~\ref{cross} avoids precisely this inference.

\section{The decision problems}\label{sec:decision}

\begin{proof}[Proof of the decision assertions in Theorem~\ref{main}]
Fix the family and $q$ of Section~\ref{sec:spread}. Given $e$, run
through $p=p(e,j)$ for $j=0,1,\ldots$, skipping $q$. Compute $\lambda_p$,
choose a place above $q$, and test membership in the two fixed good
opens before and after reduction. These tests use arithmetic of
algebraic numbers and finite fields. Only finitely many candidate
primes can fail by Section~\ref{sec:prime}, so the search always
terminates. Set $s_e=\lambda_p$ for the first accepted prime. The family,
the chosen $q$ and the polynomials defining the opens constitute
fixed finite data of the reduction.

If program $e$ halts, then $p\in\Pset$. Proposition~\ref{prop:ideal}
in characteristic zero gives $Z_{\lambda_p}(F)\ne\varnothing$, so the plane
\eqref{eq:plane} gives a rational parametrization of $X_{\lambda_p}$.
Conversely retract rationality forces $p\in\Pset$ by \eqref{eq:back},
so $e$ halts. The implications from rationality to stable rationality
and then to retract rationality prove \eqref{eq:halt}.

For the upper bounds enumerate rational maps and candidate inverses
over $\QQ$, checking their identities on dense opens by polynomial
arithmetic. For stable rationality dovetail over the number of added
coordinates. For retract rationality enumerate the two morphisms on
open charts, requiring that their composite be defined and equal the
identity on a nonempty open of the variety. Domains, identities and
nonemptiness are checked by elimination. The finite presentation
argument of Section~\ref{sec:chain} works for all three predicates,
so extension from $\QQ$ to $\C$ preserves the answers. This proves
computable enumerability and hence completeness. Finally the smooth
proper complex family over the connected curve $U(\C)$ has
diffeomorphic fibers by Ehresmann's theorem.
\end{proof}

\begin{cor}\label{cor:dense}
The rational fibers and the fibers failing retract rationality are
both Zariski dense in the parameter line. The reduction persists on
every smaller nonempty open defined over $\Q$.
\end{cor}
\begin{proof}
Fix one halting program and one nonhalting program. Each has infinitely
many associated primes, and all but finitely many give admissible
parameters. Distinct primes give distinct parameters by \eqref{eq:ideal}.
Removing finitely many more parameters preserves the argument.
\end{proof}

If a computable function of the input bounded the degrees of a
parametrization and its inverse whenever the fiber is rational, then
a bounded search on coefficient spaces over an algebraically closed
field would decide rationality. The same argument excludes simultaneous
computable bounds on the number of stabilizing coordinates and both
witness degrees for stable rationality.

\section{Degree-two parametrizations and Cremona involutions}\label{sec:cover}

Write $\sigma$ for the reflection negating the first affine coordinate
of $\PP^N$ and fixing the others, where $N$ is given in
\eqref{eq:dimension}.
\begin{cor}\label{conj}
There is a family of birational involutions $\iota_s$ of $\PP^N$,
given by rational formulas over $\Q(s)$ of bounded degree, for
which both questions below are computably enumerable complete on
algebraic inputs $s$ in a nonempty open of the line. Conjugacies
are taken over $\C$.
\begin{enumerate}
\item Is $\iota_s$ birationally conjugate to $\sigma$?
\item Does such a conjugacy exist after adjoining some finite number of fixed coordinates to both actions?
\end{enumerate}
On negative instances of the reduction even stabilization cannot give a linear action.
\end{cor}
\begin{proof}
Write $K_B=k(B)$ in characteristic zero and use the smooth quadratic
model of the generic fiber over $B$. Adjoin $z^2=-u_1=-x_0$.
This gives a quadratic extension $K_B(z)$ rational over $k$, by
elimination of $x_0$. Set
\[
 W=0,\qquad Z_{2r-1}=zL_r,\qquad Z_{2r}=L_r,\qquad L_r\in K_B(z)^n .
\]
For each $i$ the paired terms in $A_i$ sum to
\[
   a_r q_i(zL_r)+u_1a_rq_i(L_r)=a_r(z^2+u_1)q_i(L_r)=0 .
\]
All perturbations vanish as well. This applies to the last equation
of the pencil with its base-dependent coefficients. The vector space
of these solutions has dimension $nh/2\ge h$. Restrict to $h$ free
coordinates to get a projective $(h-1)$-plane. Projection as in
Lemma~\ref{smooth} makes the quadratic model rational over $K_B(z)$.

Geometric integrality of the generic fiber over $K_B$ implies that
the extension stays a field of degree two over $k(X_s)$. Its function
field is purely transcendental of degree $N$ over $k$. This proves
the degree-two assertion of Theorem~\ref{main}. The nonidentity deck
map in the resulting rational coordinates gives $\iota_s$, with
invariant field $k(X_s)$. The plane, linear projection and inverse
matrix give rational formulas over $\Q(s)$. Shrink $U$ once more to
retain these identities and nonzero denominators at the generic point
of each remaining fiber. Clearing denominators gives a uniform degree
bound. Corollary~\ref{cor:dense} preserves the reduction.

On a halting input the arithmetic solution supplies a plane over
$K_B$ before adjoining $z$, with $k=\C$. Use these rational coordinates
for the generic fiber. Retain all base coordinates except $x_0$, which
is replaced by $z$. In these coordinates the involution is $\sigma$.
This proves conjugacy.

On a nonhalting input the invariant field is not retract rational.
Adjoining fixed variables adjoins just those variables to the invariant
field, by the degree-two field extension. Every projective linear
involution over $\C$ has rational invariant field. Indeed, scale a
representative to square to the identity, diagonalize, and use an
affine eigenchart. Keep the fixed variables and take the square of
one negated variable and the ratios of the others to it. Thus a stable
conjugacy to a linear action would imply stable rationality of $X_s$,
contradicting \eqref{eq:back}. Conjugating maps and inverses, as well
as the finite number of fixed coordinates, can be enumerated as in
Section~\ref{sec:decision}.
\end{proof}

\end{document}